\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\tw}{T}
\newcommand{\norm}[1]{\lVert #1\rVert_1}
\newcommand{\nrm}[1]{\lVert #1\rVert_2}
\newcommand{\hel}{\mathrm{h}}
\newcommand{\sg}{\sigma}

\title{Repeated Averages Mix as Fast as the Random Walk\\ on Graphs of Bounded Degree}
\hypersetup{pdftitle={Repeated Averages Mix as Fast as the Random Walk on Graphs of Bounded Degree},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In each step of the repeated averages process a uniformly random edge of a connected graph with $n$ vertices is chosen, and the values at its two ends are replaced by their average. The mean of the process is a lazy random walk. So the $L^1$ mixing time $t_\eps$ of the averages is at least the mixing time $\tw_\eps$ of this walk, and it is known to be at most of order $\tw_\eps\log n$. We show that the factor $\log n$ is not needed on graphs of bounded degree: there $t_\eps$ and $\tw_\eps$ have the same order.
For regular graphs without parallel edges we show that $t_\eps$ has the order of $\max\{\tw_\eps,n\log n\}$ if the degree is at least a fixed power of $n$, and the order of $\tw_\eps$ if $\tw_\eps$ is at least $n^{1+a}$ for a fixed $a>0$. With parallel edges this order can fail by a factor $\log n$.
On every graph, $t_\eps$ has the order of $\tw_\eps$ plus the time at which the expected entropy of the averages reaches a small fraction of $\log n$.
\end{abstract}

\section{Introduction}

Let $G$ be a connected graph with $n\ge2$ vertices, edge set $E$ and maximum degree $\Delta$. Parallel edges are allowed, and a simple graph has none. In each step a uniformly random edge $ij$ is chosen, and both $v_i$ and $v_j$ are replaced by $(v_i+v_j)/2$. For $0<\eps<1$ let $t_\eps$ be the least $t$ with $\E\norm{v(t)-\bar v}\le\eps$ for every start with $\norm{v(0)}=1$, where $\bar v$ is the constant vector with the same sum. By convexity one may take the starts $e_x$, and then $\bar v=1/n$.

The mean is $\E v(t)=M^tv(0)$ with $M=I-pL$, $p=1/(2|E|)$, where $L$ is the Laplacian of $G$. The matrix $M$ is the transition matrix of a random walk that crosses each incident edge with probability $p$ per step. Let $\tw=\tw_\eps$ be the least $t$ with $\max_x\norm{M^te_x-1/n}\le\eps$. Let $\gamma=|E|/\lambda_2$ with the smallest positive eigenvalue $\lambda_2$ of $L$.

\paragraph{Known bounds.} By Jensen's inequality $t_\eps\ge\tw$. In \cite{MSW} it is shown that
\[t_\eps\ge\frac{1-\eps}{2\log2}\,n\log n-O(n)\qquad\text{and}\qquad t_\eps=O\bigl(\gamma(\log n+\log(1/\eps))\bigr).\]
Since $\gamma\le C_\eps\tw$ for $n\ge3$ (Section~\ref{sec:prelim}), this gives
\[\tw\le t_\eps\le C_\eps\,\tw\log n .\]
There are graphs on which $t_\eps$ exceeds $\max\{\tw,n\log n\}$ by a factor of order $\log n$ \cite{Mix}. These graphs have very unequal and large degrees. The question here is on which graphs the walk determines the time of the averages.

\paragraph{Related work.} The two times were known to have the same order for several families of graphs: bounded-degree expanders and cycles \cite{MSW}, and graphs that satisfy a Nash inequality of fixed dimension, such as tori and boxes \cite{QS}. On random regular graphs of fixed degree the process has a cutoff in $L^1$, at a time that exceeds the one of the walk by a constant factor larger than $1$ \cite{YZ}. So on graphs of bounded degree the two times can differ by a constant factor, and Theorem~\ref{thm:bounded} shows that they never differ by more. A criterion for a cutoff at the time when the entropy of the averages is close to $\log n$, under a condition on the spectral gap, is also given in \cite{YZ}. Theorem~\ref{thm:entropy} concerns the order of the mixing time only, but it needs a small fraction of this entropy and no spectral gap. The cutoff in $L^2$ on random regular graphs is studied in \cite{CQSb}.

\paragraph{Results.} All constants $C_\eps$, $c_\eps$ are positive and depend on $\eps$ only.

\begin{theorem}[bounded degree]\label{thm:bounded}
Let $\Lambda=\log(e\Delta)$. Then $\tw\le t_\eps\le C_\eps\Lambda^2\log^2(e\Lambda)\,\tw$. In particular, on connected graphs of maximum degree at most $\Delta$, $t_\eps$ has the same order as $\tw$, with constants that depend on $\Delta$ and $\eps$ only.
\end{theorem}

\begin{theorem}[every graph]\label{thm:entropy}
For $0<\beta<1-\eps/2$ let $S_\beta$ be the least $t$ with $\min_x\E H(v^x(t))\ge\beta\log n$, where $v^x$ is the process started at $e_x$ and $H$ is the entropy. There are $C$ and $n_0$, depending on $\beta$ and $\eps$ only, with
\[\max\{\tw,S_\beta\}\le t_\eps\le C(\tw+S_\beta)\qquad\text{for }n\ge n_0 .\]
\end{theorem}

\begin{theorem}[simple regular graphs]\label{thm:regular}
Let $a>0$, and let $G$ be a connected simple $d$-regular graph. There is $C=C(a,\eps)$ with the following properties.
\begin{enumerate}[(a)]
\item If $d\ge n^a$, then $t_\eps\le C\max\{\tw,n\log n\}$, and $t_\eps\ge c_\eps\max\{\tw,n\log n\}$ for $n\ge n_0(\eps)$.
\item If $\tw\ge n^{1+a}$, then $\tw\le t_\eps\le C\tw$.
\item For all $d$ and all $n\ge3$, $t_\eps\le C_\eps(\log n)^{2/3}(e+\log\log n)^2(\tw+n\log n)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[parallel edges]\label{thm:parallel}
There are regular graphs with parallel edges and $n\to\infty$ on which $t_\eps$ has the order of $\log n\cdot\max\{\tw,n\log n\}$, for every fixed $\eps\in(0,1)$.
\end{theorem}

\begin{theorem}[return probabilities]\label{thm:return}
Let $R$ be the least $t$ with $\max_xM^t(x,x)\le3/(2n)$. Then $t_\eps\le C_\eps R$ on every connected graph.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Graphs & Previous best upper bound & Here\\
\midrule
bounded degree & $\tw\log n$, implied by \cite{MSW} & $\tw$\\
simple regular, $d\ge n^a$ & $\tw\log n$, implied by \cite{MSW} & $\max\{\tw,n\log n\}$\\
simple regular, $\tw\ge n^{1+a}$ & $\tw\log n$, implied by \cite{MSW} & $\tw$\\
\bottomrule
\end{tabular}
\caption{Order of the upper bound for $t_\eps$, for fixed $\eps$, $a$ and $\Delta$. The bounds in the last column are tight.}
\end{table}

\paragraph{Idea.} Two steps lead to Theorems~\ref{thm:bounded} and~\ref{thm:entropy}. First, $v^x(t)$ is the law of a random walk in the random environment of the chosen edges. We show that its entropy grows at least by the information about a single step that is still visible in the end, and that on graphs of maximum degree $\Delta$ this is at least a fraction of order $1/\Lambda$ of the entropy growth of the walk $M$. So at a time of order $\tw$ the averages have an entropy of order $\log n$. Second, once this holds, most of the mass has small entries. One more block of steps then splits the vector into its mean, which the walk has mixed already, and a noise whose squared $L^2$ norm is smaller by a fixed power of $n$. A bounded number of blocks makes the noise small in $L^1$.

Whether $\max\{\tw,n\log n\}$ is the right order on all simple regular graphs is open. The cases left are those in which $d$ grows more slowly than every power of $n$ and $\tw=n^{1+o(1)}$.

\section{Preliminaries}\label{sec:prelim}

Logarithms are natural, $|\cdot|_2$ is written $\nrm\cdot$, and $n$ is at least $3$ since for $n=2$ one step finishes. Put $\rho(t)=\frac12\max_{x,y}\norm{M^te_x-M^te_y}$. Then $\rho(\tw)\le\eps$ and $\rho(s+t)\le\rho(s)\rho(t)$. If $z$ has sum $0$, then $\norm{M^tz}\le\rho(t)\norm z$.

For an edge $e=ij$ let $\delta_e=e_i-e_j$. If $A$ is the averaging matrix of a random step, then $\E A=M$ and $Av=v-\frac12g_e\delta_e$ with $g_e=\langle\delta_e,v\rangle$ for the chosen edge $e$. So
\begin{equation}\label{diss}
\nrm v^2-\E\nrm{Av}^2=\tfrac12\E g_e^2=\langle v,(I-M)v\rangle .
\end{equation}
The eigenvalues of $L$ are at most $2\Delta\le2|E|$, so $0\le M\le I$ and $M^2\le M$.

\paragraph{The bound by $\gamma$.} By \eqref{diss}, $\E\nrm{v(t)-\bar v}^2\le(1-1/(2\gamma))^t$, and $\norm\cdot\le n^{1/2}\nrm\cdot$. This gives, also with parallel edges,
\begin{equation}\label{U}
t_\eps\le4\gamma(\tfrac12\log n+\log(1/\eps))+1 .
\end{equation}
Moreover $\gamma\le C_\eps\tw$: an eigenvector $z$ of $\lambda_2$ satisfies $(1-\lambda_2p)^\tw\norm z=\norm{M^\tw z}\le\eps\norm z$, and $\lambda_2p=1/(2\gamma)\le1/(n-1)\le\frac12$, since $\lambda_2\le\frac n{n-1}\min_x\deg x$ and $n\min_x\deg x\le2|E|$. With $\log(1/(1-u))\le(2\log2)u$ for $0\le u\le\frac12$ we get $\tw\ge\gamma\log(1/\eps)/\log2$.

\section{A bound by the gradient of the walk}

Let $\kappa(t)=\frac12\max_e\nrm{M^t\delta_e}^2$, so $\kappa(0)=1$.

\begin{proposition}\label{prop:grad}
Let $0<c\le2$, $n\ge4/\eps^2$ and $N=1+\lceil16/c\rceil$. If $U$ is an integer with $\rho(U)\le\eps/(8N)$, $\kappa(U)\le n^{-c}$ and $U\ge\frac c4\log n$, then $t_\eps\le NU$.
\end{proposition}

\begin{proof}
For each $e$, $\frac12\nrm{M^t\delta_e}^2$ is a sum of terms $w_j\mu_j^t$ with $w_j,\mu_j\ge0$. It is non-increasing and log-convex in $t$, with value $1$ at $t=0$. So it is at most $n^{-ca/U}$ for $t=a\le U$ and at most $n^{-c}\le n^{-ca/(2U)}$ for $U\le a\le2U$. With $q=n^{-c/(2U)}$,
\begin{equation}\label{kap}
\kappa(a)\le q^a\qquad(0\le a\le2U).
\end{equation}
For the noise $\zeta=Av-Mv$ of one step, a variance is at most the second moment about any point, so
\begin{equation}\label{noise}
\E\nrm{M^a\zeta}^2\le\E\nrm{M^a(Av-v)}^2=\tfrac14\E g_e^2\nrm{M^a\delta_e}^2\le\kappa(a)\bigl(\nrm v^2-\E\nrm{Av}^2\bigr).
\end{equation}

\emph{Blocks.} Start from $y_0=e_x$. Let $\Phi_k$ be the product of the averaging matrices of the steps $(k-1)U+1,\dots,kU$, and $y_k=\Phi_ky_{k-1}-M^Uy_{k-1}$. Then
\[v(NU)=y_N+\sum_{k=1}^N\Phi_N\cdots\Phi_{k+1}M^Uy_{k-1}.\]
Each $\Phi_k$ is an $L^1$ contraction that fixes the constant vectors. The term $k=1$ is $1/n$ plus an error of norm at most $2\rho(U)$. For $k\ge1$ the vector $y_k$ has sum $0$, $\norm{y_1}\le2$ and $\norm{y_{k+1}}\le(1+\rho(U))\norm{y_k}$. As $N\rho(U)\le\eps/8$,
\begin{equation}\label{blocks}
\norm{v(NU)-1/n}\le\norm{y_N}+2N\rho(U)e^{1/8}\le\norm{y_N}+0.3\,\eps .
\end{equation}

\emph{The norm of $y_N$.} Let $w(s)$ be the process that starts block $k$ at $y_{k-1}$, is averaged in each step, and is set to $y_k$ at time $kU$. Let $F(s)=\E\nrm{w(s)}^2$, taken after this removal at the times $kU$. Since $\Phi_ky_{k-1}=M^Uy_{k-1}+y_k$ with $\E[y_k\mid y_{k-1}]=0$, a removal does not increase $F$. So $F$ is non-increasing, and the loss \eqref{diss} in step $\sg+1$ is at most $F(\sg)-F(\sg+1)$.
Let $\zeta_\sg$ be the noise of step $\sg+1$. Unrolling a block gives $y_{k-1}=\sum_\sg M^{(k-1)U-1-\sg}\zeta_\sg$ over $(k-2)U\le\sg<(k-1)U$, for $k\ge2$. Hence for $(k-1)U\le s<kU$, $k\ge2$, the vector $w(s)$ is the sum of $M^{s-1-\sg}\zeta_\sg$ over $(k-2)U\le\sg<s$. The $\zeta_\sg$ are martingale differences, so the summands are orthogonal, and all exponents are below $2U$. By \eqref{kap} and \eqref{noise}, for $U\le s\le NU$,
\[F(s)\le S(s):=\sum_{0\le\sg<s}q^{s-1-\sg}\bigl(F(\sg)-F(\sg+1)\bigr).\]
By definition $S(s+1)=qS(s)+F(s)-F(s+1)$. Put $Y=F+S$. For $s\ge U$ we have $S\ge Y/2$, so
\[Y(s+1)=Y(s)-(1-q)S(s)\le\tfrac{1+q}2Y(s).\]
Also $S(U)\le F(0)-F(U)$, so $Y(U)\le1$ and $F(NU)\le(\frac{1+q}2)^{(N-1)U}$. Write $q=e^{-b}$ with $b=c\log n/(2U)\le2$. Then $\frac{1+q}2=e^{-b/2}\cosh(b/2)\le e^{-b/2+b^2/8}\le e^{-b/4}$, so $F(NU)\le n^{-c(N-1)/8}\le n^{-2}$. Hence $\E\norm{y_N}\le(nF(NU))^{1/2}\le n^{-1/2}\le\eps/2$, and \eqref{blocks} gives the claim.
\end{proof}

We also use
\begin{equation}\label{ret}
\kappa(t)\le2\max_xM^{2t}(x,x),
\end{equation}
which follows from $\nrm{M^t\delta_e}^2\le2M^{2t}(i,i)+2M^{2t}(j,j)$.

\begin{proof}[Proof of Theorem~\ref{thm:return}]
For $2t\ge R$, $\norm{M^te_x-1/n}^2\le nM^{2t}(x,x)-1\le\frac12$, so $\rho(t)\le2^{-1/2}$ and $\rho(jt)\le2^{-j/2}$. By \eqref{ret}, $\kappa(t)\le3/n\le n^{-1/2}$ for $n\ge9$. Also $M^t(x,x)\ge(1-\Delta p)^t\ge2^{-t}$, so $R\ge\log_2(2n/3)$. Apply Proposition~\ref{prop:grad} with $c=\frac12$ and a multiple of $R$ for $n\ge n_0(\eps)$. For smaller $n$ use \eqref{U} and $\gamma\le CR$, which follows from $\rho(R)\le2^{-1/2}$ as in Section~\ref{sec:prelim}.
\end{proof}

\section{Simple regular graphs}

Let $G$ be simple and $d$-regular. Then $p=1/(nd)$, and the walk jumps with probability $1/n$ per step, to a uniform neighbour.

\begin{lemma}\label{lem:dense}
$M^t(x,x)\le(1-1/n)^t+1/d$.
\end{lemma}
\begin{proof}
If there was a jump, the last one went to a uniform neighbour of its starting vertex. In a simple graph it hits $x$ with probability at most $1/d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:regular}(a)]
Let $n$ be so large that $d\ge16$. For $U\ge\frac12n\log d$, Lemma~\ref{lem:dense} and \eqref{ret} give $\kappa(U)\le4/d\le d^{-1/2}\le n^{-a/2}$. Proposition~\ref{prop:grad} with $c=\min\{a/2,2\}$ and $U=\max\{C'\tw,\lceil n\log n\rceil\}$ gives the upper bound for $n\ge n_0(a,\eps)$. For smaller $n$ use \eqref{U} and $\gamma\le C_\eps\tw$. The lower bound follows from $t_\eps\ge\tw$ and \cite{MSW}.
\end{proof}

\begin{lemma}\label{lem:nash}
On a connected simple $d$-regular graph, $M^{2t}(x,x)\le\max\{2/n,(20n/t)^{1/2}\}$ for all $t\ge1$.
\end{lemma}
\begin{proof}
Let $f=M^te_x$ and $D=\nrm f^2=M^{2t}(x,x)$, and suppose $D\ge2/n$. Let $m=\max f$, attained at $z$. As $\sum f=1$, $m\ge D\ge2/n$. Let $B=\{f>m/2\}$. Then $|B|<2/m\le n$, so $B$ is not the whole vertex set. Let $Q=\sum_{ij\in E}(f_i-f_j)^2$. We claim $Q\ge dm^3/40$.

If $md\ge4$, then $|B|<d/2$ and $z$ has at least $d/2$ neighbours outside $B$, so $Q\ge\frac d2(\frac m2)^2\ge dm^3/8$.

If $md<4$, let $z=x_0,\dots,x_k$ be a shortest path from $z$ to the complement of $B$. If $k\ge2$ and $j=\lfloor(k-2)/3\rfloor$, the closed neighbourhoods of $x_0,x_3,\dots,x_{3j}$ are disjoint and lie in $B$, so $(j+1)(d+1)<2/m$. Then $k\le3(j+1)+1<6/(md)+4/(md)=10/(md)$, and for $k=1$ the same bound holds. By the Cauchy--Schwarz inequality along the path, $Q\ge(m/2)^2/k\ge dm^3/40$.

Since $M^2\le M$, one step lowers $D$ by
\[\langle f,(I-M^2)f\rangle\ge\langle f,(I-M)f\rangle=Q/(nd)\ge D^3/(40n).\] By convexity of $u^{-2}$, $D^{-2}$ grows by at least $1/(20n)$ per step while $D\ge2/n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:regular}(b)]
We may take $a\le2$. For $U\ge\tw$, \eqref{ret} and Lemma~\ref{lem:nash} give, for large $n$,
\[\kappa(U)\le\max\{4/n,9n^{-a/2}\}\le n^{-a/4}.\] Apply Proposition~\ref{prop:grad} with $c=a/4$ and $U=C'\tw$. For the remaining $n$ use \eqref{U}.
\end{proof}

\begin{corollary}\label{cor:dense}
Let $\Lambda'=\max\{1,\log n/\max\{1,\log d\}\}$. On connected simple $d$-regular graphs, $t_\eps\le C_\eps\Lambda'\log(e\Lambda')(\tw+n\log n)$.
\end{corollary}
\begin{proof}
For $n<\max\{16,4/\eps^2\}$ and for $d<16$, where $\Lambda'$ has the order $\log n$, use \eqref{U} and $\gamma\le C_\eps\tw$. Otherwise take $c=\log d/(2\log n)$. As above, $\kappa(U)\le d^{-1/2}=n^{-c}$ for $U\ge\frac12n\log d$. In Proposition~\ref{prop:grad} the number $N$ has the order $\Lambda'$, and $U=\max\{C_\eps\log(eN)\tw,\lceil n\log d\rceil\}$ is allowed. Then $NU$ gives the bound, as $Nn\log d=O(n\log n)$.
\end{proof}

\section{Entropy of the averages}\label{sec:entropy}

Let $a_1,a_2,\dots$ be the chosen edges and $A_1,A_2,\dots$ their averaging matrices. Let $X$ be the walk in this environment: if $X_{s-1}$ is an end of $a_s$, then $X_s$ is a fair choice of the two ends, and otherwise $X_s=X_{s-1}$. Then $v^x(t)$ is the law of $X_t$ given $X_0=x$ and $a_1,\dots,a_t$. Without the environment $X$ is the chain $M$.

Take $X_0$ uniform. Then every $X_s$ is uniform. Let
\[H_r=H(X_r\mid X_0),\qquad h_x(t)=\E H(v^x(t)),\qquad h(t)=\tfrac1n\sum_xh_x(t)=H(X_t\mid X_0,a_1,\dots,a_t),\]
and let $J_r=I(X_{r+1};X_1\mid X_0,a_1)$, the information about the choice in the first step that is left $r$ steps later.

\begin{lemma}\label{lem:info}
$h(t)\ge\sum_{r=0}^{t-1}J_r$.
\end{lemma}
\begin{proof}
By the chain rule $H_t-h(t)=\sum_sI(X_t;a_s\mid X_0,a_{<s})$. As $a_s$ is independent of $(X_0,a_{<s},X_{s-1})$, each term is at most
\[I(X_t;a_s\mid X_{s-1},X_0,a_{<s})=I(X_t;a_s\mid X_{s-1})=I(X_{r+1};a_1\mid X_0),\qquad r=t-s,\]
by the Markov property and stationarity. This equals
\[H_{r+1}-H(X_{r+1}\mid X_0,a_1)=H_{r+1}-\bigl(H(X_{r+1}\mid X_1)+J_r\bigr)=H_{r+1}-H_r-J_r .\]
Sum over $r$ and use $H_0=0$.
\end{proof}

\begin{lemma}\label{lem:compare}
Let $q=\Delta/(2|E|)\le\frac12$ and $b=\lceil1/q\rceil$. There is an absolute constant $C_*$ with $H_{r+b}-H_r\le C_*\Lambda\,b\,J_r$ for all $r\ge0$.
\end{lemma}
\begin{proof}
Let $P_y=M^re_y$, $\hel^2(P,Q)=\sum(P^{1/2}-Q^{1/2})^2$ and $D=\sum_{ij\in E}\hel^2(P_i,P_j)$. Given $X_0=i$ and $a_1=ij$, $X_1$ is a fair choice. So $J_r=\frac2{n|E|}\sum_{ij}\mathrm{JS}(P_i,P_j)$ with the Jensen--Shannon divergence, and $\mathrm{JS}\ge\hel^2/4$ gives
\begin{equation}\label{J}
J_r\ge\frac D{2n|E|},\qquad\text{so}\qquad bJ_r\ge\frac{2|E|}\Delta\cdot\frac D{2n|E|}=\frac D{n\Delta}.
\end{equation}

Pad every vertex with loops to degree $\Delta$. A step of $M$ is an attempt with probability $q$, and an attempt uses a uniform one of the $\Delta$ slots at the present vertex. The number $k$ of attempts in $b$ steps has the law $\mathrm{Bin}(b,q)$, is independent of $X_0$, and $1\le bq\le\frac32$, $\Pb(k)\ge k^{-k}/8$.

Put $\pi=M^b$ and $R_z=\sum_y\pi(z,y)P_y=M^{r+b}e_z$. Then
\[H_{r+b}-H_r=I(X_{r+b};X_b\mid X_0)=\frac1n\sum_z\sum_y\pi(z,y)\,\mathrm{KL}(P_y\,\|\,R_z).\]
As $P_y\le R_z/\pi(z,y)$, $\mathrm{KL}(P_y\|R_z)\le(2+\log(1/\pi(z,y)))\hel^2(P_y,R_z)$. If $k$ attempts led from $z$ to $y$, then $\pi(z,y)\ge\Pb(k)\Delta^{-k}$, so the first factor is at most $g(k)=2+\log8+k\log(k\Delta)$, with $0\log0=0$. By convexity
\[\hel^2(P_y,R_z)\le2\hel^2(P_y,P_z)+2\sum_{y'}\pi(z,y')\hel^2(P_z,P_{y'}).\]
Given $k$, each attempt uses a uniform pair of a vertex and a slot. By the Cauchy--Schwarz inequality along the path, $\E[\hel^2(P_{X_0},P_{X_b})\mid k]\le k^2\cdot2D/(n\Delta)$. Hence
\[H_{r+b}-H_r\le\frac{4D}{n\Delta}\bigl(\E[g(k)k^2]+\E g(k)\,\E k^2\bigr)\le C_*\Lambda\frac D{n\Delta},\]
and \eqref{J} gives the claim.
\end{proof}

\begin{proposition}\label{prop:entropy}
There are an absolute constant $C$ and $\beta=1/(4C_*\Lambda)$ such that, if $\log n\ge C\Lambda$, every start has $h_x(t_0)\ge\beta\log n$ at some time $t_0\le C_\eps\log(e\Lambda)\,\tw$.
\end{proposition}
\begin{proof}
The sequence $H_r$ is non-decreasing, and $H_b\le\E[k]\log\Delta+H(k)\le C\Lambda$. Since
\[\sum_{r<t}(H_{r+b}-H_r)=\sum_{t\le r<t+b}H_r-\sum_{r<b}H_r\ge b(H_t-H_b),\]
Lemmas~\ref{lem:info} and~\ref{lem:compare} give $h(t)\ge(H_t-C\Lambda)/(C_*\Lambda)$.

By concavity of the entropy and independence of the steps,
\[h_x(t_1+t_2)\ge\sum_yM^{t_1}(x,y)h_y(t_2)\ge h(t_2)-\rho(t_1)\log n .\]
Choose $t_2$ with $\rho(t_2)\le\frac18$. The continuity bound for the entropy, averaged over the starts, gives $H_{t_2}\ge\frac78\log n-1$. Choose $t_1$ with $\rho(t_1)\le1/(4C_*\Lambda)$. For $\log n\ge C\Lambda$ with a larger $C$ this gives $h_x(t_1+t_2)\ge\beta\log n$. Both times are at most $C_\eps\log(e\Lambda)\tw$, since $\rho(j\tw)\le\eps^j$.
\end{proof}

\section{From a little entropy to mixing}

\begin{proposition}\label{prop:boost}
Let $0<\beta<1$, $\delta=\beta/2$, $N=\lceil8/\delta\rceil$, $\eta=\eps/(128N)$, $K=\lceil\frac4\beta\log\frac1\eta\rceil$ and $j=\lceil1/\log(1/\eps)\rceil$. Suppose that $h_x(t_0)\ge\beta\log n$ for all $x$, and that $\log n\ge4/\beta$, $K\le n^{\delta/2}$ and $n^{-3/2}\le\eps/2$. Then $t_\eps\le2NK\max\{t_0,j\tw\}$.
\end{proposition}
\begin{proof}
\emph{Light and heavy entries.} Let $\ell$ be the mass of $v^x(t_0)$ on entries of size at most $n^{-\delta}$. Then $H(v^x(t_0))\le\delta\log n+\ell\log n+1/e$, so $\E\ell\ge\beta/4$ for every $x$. Take $K$ independent blocks of $t_0$ steps with products $\Phi_1,\dots,\Phi_K$, and split the entries of each into light and heavy ones, $\Phi_k=\Phi_k^{\mathrm l}+\Phi_k^{\mathrm h}$. Put $\Phi=\Phi_K\cdots\Phi_1$, $R=\Phi_K^{\mathrm h}\cdots\Phi_1^{\mathrm h}$ and
\[\Gamma=\Phi-R=\sum_{k=1}^K\Phi_K\cdots\Phi_{k+1}\,\Phi_k^{\mathrm l}\,\Phi_{k-1}^{\mathrm h}\cdots\Phi_1^{\mathrm h}.\]
By independence every expected column sum of $R$ is at most $(1-\beta/4)^K\le\eta$. Every entry of $\Gamma$ is at most $Kn^{-\delta}$, since the column sums of the heavy parts are at most $1$ and averaging does not raise a maximum. Both bounds stay true if $\Gamma$ and $R$ are multiplied from the left by further averagings.

\emph{One round.} Let $U=K\max\{t_0,j\tw\}$. Let $\Phi'$ be the product of the steps $1,\dots,U$, let $\Phi''=\Gamma+R$ be that of the steps $U+1,\dots,2U$, and let $y$ be a vector independent of both. With $u_s=M^sy$ and the product $\Phi(s,t)$ of the steps $s+1,\dots,t$, telescoping gives
\[\Phi'y=M^Uy+\xi,\qquad\xi=\sum_{s=0}^{U-1}\Phi(s+1,U)(A_{s+1}-M)u_s .\]
The matrix $B_s=\Gamma\,\Phi(s+1,U)$ does not depend on $A_{s+1}$. The vectors $B_s(A_{s+1}-M)u_s$ are orthogonal in mean: for $s<s'$ the one with index $s$ has mean $0$ given all other steps, and the one with index $s'$ does not contain $A_{s+1}$. For a probability vector $w$, $\nrm{B_sw}^2$ is at most the largest entry times the mass, so at most $Kn^{-\delta}$. As the entries are non-negative, $\nrm{B_s\delta_e}^2\le2Kn^{-\delta}$. By \eqref{diss},
\[\E\nrm{B_s(A_{s+1}-M)u_s}^2\le\tfrac14\E g_e(u_s)^2\nrm{B_s\delta_e}^2\le Kn^{-\delta}\langle u_s,(I-M)u_s\rangle\le Kn^{-\delta}\bigl(\nrm{u_s}^2-\nrm{u_{s+1}}^2\bigr),\]
with the expectation also over $y$ where needed. Summing over $s$,
\begin{equation}\label{gain}
\E\nrm{\Gamma\xi}^2\le Kn^{-\delta}\,\E\nrm y^2 .
\end{equation}
The other parts are small in $L^1$. Since $\xi$ is independent of $R$, $\E\norm{R\xi}\le\eta\E\norm\xi\le2\eta\E\norm y$. If $y$ has sum $0$, then $\norm{\Phi''M^Uy}\le\rho(U)\norm y$, and for $y=e_x$ this vector is $1/n$ plus an error of norm at most $2\rho(U)$. Let $y^+$ be $\Gamma\xi$ minus its mean. Its $L^2$ norm is no larger, and as $\xi$ has sum $0$, the mean part has $L^1$ norm at most $\norm{R\xi}$. So
\[\Phi''\Phi'y=y^++\tfrac1n[y=e_x]+\text{error},\qquad\E\norm{\text{error}}\le(2\rho(U)+4\eta)\E\norm y .\]
Also $\E\norm{y^+}\le2+2\rho(U)+4\eta$ for $y=e_x$, and $\E\norm{y^+}\le(1+2\rho(U)+4\eta)\E\norm y$ if $y$ has sum $0$.

\emph{Iteration.} Use $N$ rounds from $y_0=e_x$. As $U\ge Kj\tw$, $\rho(U)\le\eps^{jK}\le e^{-K}\le\eta$, so $2\rho(U)+4\eta\le6\eta\le\eps/(16N)$. Later rounds contract the errors in $L^1$, and all $\E\norm{y_k}$ are at most $3$. So the errors add up to at most $3\eps/16$. By \eqref{gain} and $K\le n^{\delta/2}$, $\E\nrm{y_N}^2\le n^{-N\delta/2}\le n^{-4}$, so $\E\norm{y_N}\le n^{-3/2}\le\eps/2$. Together $\E\norm{v^x(2NU)-1/n}\le\eps$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
For the upper bound take $t_0=S_\beta$ in Proposition~\ref{prop:boost}; the function $h_x$ is non-decreasing, and $N$, $K$, $j$ depend on $\beta$ and $\eps$ only. For the lower bound, $t_\eps\ge\tw$, and at time $t_\eps$ the continuity bound for the entropy and its concavity give $h_x\ge(1-\eps/2)\log n-\log2\ge\beta\log n$ for large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounded}]
Take $\beta=1/(4C_*\Lambda)$ and $t_0$ from Proposition~\ref{prop:entropy}. In Proposition~\ref{prop:boost}, $N\le C\Lambda$, $K\le C_\eps\Lambda\log(e\Lambda)$, and $j$ depends on $\eps$ only. So
\[t_\eps\le2NK\max\{t_0,j\tw\}\le C_\eps\Lambda^2\log^2(e\Lambda)\,\tw .\]
All conditions hold if $\log n\ge C_\eps\Lambda^2\log^2(e\Lambda)$. Otherwise \eqref{U} and $\gamma\le C_\eps\tw$ give $t_\eps\le C_\eps\tw\log n$, which is the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:regular}(c)]
If $\log d\le(\log n)^{1/3}$ use Theorem~\ref{thm:bounded}, and otherwise Corollary~\ref{cor:dense} with $\Lambda'\le(\log n)^{2/3}$.
\end{proof}

\section{Parallel edges}

\begin{proof}[Proof of Theorem~\ref{thm:parallel}]
Let $n$ be even and $\ell=\lceil\log n\rceil$. Let $G$ be the complete graph on $n$ vertices plus $n\ell$ further parallel copies of each edge of a fixed perfect matching. It is regular of degree $d=n-1+n\ell$, $|E|=nd/2$ and $p=1/(nd)$.

\emph{The walk.} The edges of the complete graph move the walk to each other vertex with probability $p$. So with probability $np=1/d$ per step the position is replaced by a uniform vertex. The matching edges keep the uniform law. Hence $\norm{M^te_x-1/n}\le2(1-1/d)^t$, and $\tw\le\lceil d\log(2/\eps)\rceil$. As $n\log n\le d$, $\max\{\tw,n\log n\}=O_\eps(d)$.

\emph{Lower bound for $t_\eps$.} Let $V_P$ be the mass of the matched pair $P$, and let $H_2$ be the entropy of $(V_P)$ to the base $2$. Averaging inside a pair does not change $V$. Averaging over an edge between $P$ and $P'$ keeps $V_P+V_{P'}$ and changes the entropy by at most $V_P+V_{P'}$. Each pair has $2(n-2)$ edges to other pairs, so $\E H_2$ rises per step by at most $2(n-2)/|E|\le4/d$, and $\E H_2(t)\le4t/d$. At most $n^{1/2}$ pairs have $V_P\ge n^{-1/2}$. The mass outside these pairs is at most $2H_2/\log_2n$. With the union $B$ of these pairs, $|B|/n\le2n^{-1/2}$ and $\norm{v-1/n}\ge2(v(B)-|B|/n)$, so
\[\E\norm{v(t)-1/n}\ge2\Bigl(1-\frac{8t}{d\log_2n}-2n^{-1/2}\Bigr).\]
Hence $t_\eps\ge(c_\eps-o(1))d\log n$.

\emph{Upper bound.} Here $\lambda_2=n$, so $\gamma=d/2$, and \eqref{U} gives $t_\eps\le C_\eps d\log n$.
\end{proof}

By \eqref{U} and $\gamma\le C_\eps\tw$, no graph has a larger factor relative to $\tw$. So the proofs for simple regular graphs must use that one edge carries at most the fraction $1/d$ of the rate of a vertex, as Lemmas~\ref{lem:dense} and~\ref{lem:nash} do.

\section*{Numerical checks}
A script that tests the inequalities of the proofs on small graphs is in the folder
\begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/repeated-averages-walk-comparison}.\end{center}
The theorems are asymptotic and rest on the proofs.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{CQSb} P.~Caputo, M.~Quattropani, F.~Sau. $L^2$-cutoff for the averaging process on random regular graphs. arXiv:2603.00705, 2026.
\bibitem{MSW} R.~Movassagh, M.~Szegedy, G.~Wang. Repeated averages on graphs. \emph{The Annals of Applied Probability} 34 (2024). arXiv:2205.04535.
\bibitem{Mix} S.~Senge. The $L^1$ mixing time of repeated averages on graphs of unequal degrees. 2027. \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/repeated-averages-mixing}.
\bibitem{QS} M.~Quattropani, F.~Sau. Mixing of the averaging process and its discrete dual on finite-dimensional geometries. \emph{The Annals of Applied Probability} 33 (2023). arXiv:2106.09552.
\bibitem{YZ} D.~Yao, L.~Zhang. Repeated averaging on random $d$-regular graphs. arXiv:2609.25729, 2026.
\end{thebibliography}
\end{document}